\documentclass[11pt]{article}

\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{url}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{cite}
\usepackage{tikz}
\usepackage[hidelinks,pdfauthor={Qiyuan (Alex) Gu},pdftitle={Four-connected toroidal graphs are Hamiltonian: a proof of the Grünbaum–Nash-Williams conjecture}]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\usepackage{enumitem}
\usepackage{thm-restate}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\Crefname{theorem}{Theorem}{Theorems}
\Crefname{lemma}{Lemma}{Lemmas}
\Crefname{proposition}{Proposition}{Propositions}
\Crefname{corollary}{Corollary}{Corollaries}
\Crefname{conjecture}{Conjecture}{Conjectures}
\Crefname{definition}{Definition}{Definitions}
\Crefname{remark}{Remark}{Remarks}
\Crefname{section}{Section}{Sections}
\Crefname{figure}{Figure}{Figures}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\cP}{\mathcal P}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\cX}{\mathcal X}
\newcommand{\cI}{\mathcal I}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\reach}{\leadsto}
\newcommand{\nreach}{\not\leadsto}

\title{Four-connected toroidal graphs are Hamiltonian:\\ a proof of the Gr\"unbaum--Nash-Williams conjecture}
\author{Qiyuan (Alex) Gu\thanks{%
University of Chicago,
Chicago, IL, USA.
Email: \texttt{phoenix1203@uchicago.edu}.}
}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Gr\"unbaum and Nash-Williams independently conjectured that every $4$-connected toroidal graph has a Hamilton cycle. We prove the conjecture. For a $4$-connected nonplanar simple graph on the torus, we also show that every lattice point on the boundary of Schrijver's polygon of disjoint cycles is represented by a $2$-factor. The number of cycles in this factor is the greatest common divisor of the coordinates of the lattice point. To join the cycles we use Tutte paths in a disc and alternating paths in the universal cover of the torus.
\end{abstract}

\section{Introduction}

Whitney~\cite{Whi31} proved that every $4$-connected planar triangulation is Hamiltonian, and in 1956 Tutte~\cite{Tut56} extended this to every $4$-connected planar graph. Thomassen~\cite{Tho83} (see also~\cite{CN86}) showed that such graphs are even Hamiltonian-connected. Gr\"unbaum~\cite{Gru70} asked for the same conclusion on the projective plane and on the torus. Thomas and Yu~\cite{TY94} proved the projective plane conjecture, and Kawarabayashi and Ozeki~\cite{KO15} showed that $4$-connected projective-planar graphs are Hamiltonian-connected. For the torus the conjecture was also made independently by Nash-Williams~\cite{NW73}.

\begin{conjecture}[Gr\"unbaum~\cite{Gru70}, Nash-Williams~\cite{NW73}]\label{conj:GNW}
Every $4$-connected graph embeddable in the torus is Hamiltonian.
\end{conjecture}

Altshuler~\cite{Alt72} proved that $6$-connected toroidal graphs are Hamiltonian, and Brunet and Richter~\cite{BR95} proved the same for $5$-connected triangulations of the torus. Thomas and Yu~\cite{TY97} proved that $5$-connectivity suffices on the torus, and Kawarabayashi and Ozeki~\cite{KO16} showed that $5$-connected toroidal graphs are Hamiltonian-connected. Under the hypothesis of \Cref{conj:GNW}, Thomas, Yu and Zang~\cite{TYZ05} obtained a Hamilton path, and Kawarabayashi and Ozeki~\cite{KO11} obtained a Hamilton cycle for triangulations. Hamilton cycles are also known to exist in some further classes of toroidal graphs~\cite{NO12,FNO13}. Unlike the planar and projective-planar cases, a $4$-connected toroidal graph need not have a Hamilton cycle through each of its edges~\cite{Tho83,EM16}. We settle the conjecture.

\begin{restatable}{theorem}{mainThm}\label{thm:main}
Every $4$-connected toroidal graph has a Hamilton cycle.
\end{restatable}

One way to look for a Hamilton cycle on the torus is to prescribe how it winds around the surface. Suppose we cut the torus along a simple closed curve meeting the graph in $N$ vertices. A cycle crossing the curve in the same direction at all $N$ vertices becomes a family of disjoint paths between the two boundary circles of a cylinder. Conversely, suppose we have $N$ such paths, together containing every vertex. Number the vertices on the two circles compatibly with the identification. Disjointness forces the paths to induce a cyclic shift, say by $s$. On gluing we obtain precisely $\gcd(N,s)$ cycles. Thus even for a spanning family the choice of the winding numbers matters.

There is a natural set of winding numbers to consider. Identify $H_1(\mathbb T^2;\Z)$ with $\Z^2$. For a graph $G$ on the torus let $\cP(G)$ be the convex hull of the sums of the homology classes of families of pairwise vertex-disjoint oriented cycles of $G$. Schrijver~\cite{Sch92} showed that if $ka$ is a lattice point of $\cP(G)$, with $a$ primitive and $k>0$, then there are $k$ disjoint cycles of class $a$. On the boundary of the polygon we can impose a further condition.

\begin{restatable}{theorem}{spanningThm}\label{thm:spanning}
Let $G$ be a $4$-connected nonplanar simple graph embedded in the torus. If $ka\in\partial\cP(G)$, where $k$ is a positive integer and $a\in\Z^2$ is primitive, then $G$ has a $2$-factor consisting of $k$ cycles of class $a$.
\end{restatable}

In particular, every primitive lattice point on the boundary is the class of a Hamilton cycle. The reason for considering the boundary is that a supporting line of the polygon determines a cut of the kind described above. Every family representing a point of the corresponding edge uses all vertices of the cut. In the universal cover the two ends of the edge give different integer shifts, even when they agree modulo $N$.

To prove \Cref{thm:spanning} we cut the cylinder open along an arc. The cycles now prescribe pairs of vertices on the boundary of a disc. The choice of the arc determines how many pairs have consecutive ends. When there are at most three such pairs we can prescribe the pairing in a version of the Tutte path theorem for disjoint paths. Four-connectivity then forces the paths to cover the graph. At a vertex of the polygon the other incident edge supplies the arc. In the relative interior of an edge we construct the arc and the paths together, using an integer function on the faces.

To prove \Cref{thm:main} we must also deal with a factor having several cycles. In a disc meeting each cycle in one of a sequence of parallel paths, we would like to replace these paths by the ones on the right of \Cref{fig:join}. The new connections join the odd-numbered cycles in one chain and the even-numbered cycles in another, and join the two chains at both ends. The difficulty is that the graph need not contain paths making these connections.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=0.51cm,>=stealth,font=\small]
\foreach \offset in {0,7}{
 \begin{scope}[xshift=\offset cm]
 \draw[rounded corners=7pt] (0,.85) rectangle (4,-5.85);
 \foreach \i in {0,...,5}{
  \pgfmathtruncatemacro{\j}{\i+1}
  \fill (0,-\i) circle (1.55pt) node[left] {$p_{\j}$};
  \fill (4,-\i) circle (1.55pt) node[right] {$q_{\j}$};
 }
 \end{scope}
}
\foreach \i in {0,...,5} \draw[thick] (0,-\i)--(4,-\i);
\draw[->] (4.95,-2.5)--(6.05,-2.5);
\begin{scope}[xshift=7cm,thick]
 \draw (0,0)..controls (1.1,0) and (1.1,-1)..(0,-1);
 \draw (4,-4)..controls (2.9,-4) and (2.9,-5)..(4,-5);
 \foreach \i in {0,...,3}
  \draw (0,{-\i-2})..controls (1.7,{-\i-2}) and (2.3,-\i)..(4,-\i);
\end{scope}
\end{tikzpicture}
\caption{Joining six cycles. Outside the disc each $q_i$ is joined to $p_i$. With the new pairing the cycle visits the indices in the order $1,2,4,6,5,3$.}
\label{fig:join}
\end{figure}

The difference of the two shifts gives a lower bound on distances across the cylinder. A difference of at least two suffices for the change in \Cref{fig:join} whenever a whole path from each cycle is available. When the difference is one, failure to make the change gives short curves across the cylinder. We use these curves to separate two alternating paths in the universal cover. Each path changes the pairing by just one position, and together the two changes join all the cycles. The public repository \url{https://github.com/FireflySentinel/wp-open-math-problem-llm-experiment/tree/main/grunbaum-nash-williams} contains a Lean formalization of the proof and the latest version of this manuscript.

\section{Curves and cycles on the torus}\label{sec:torus}

We work with finite simple graphs and their lifts to the universal cover. For background on graphs embedded in surfaces we refer to~\cite{MT01}. A lattice vector is primitive if its coordinates are relatively prime. Disjoint paths or cycles are always vertex-disjoint. A $2$-factor is a spanning union of disjoint cycles. A $4$-connected graph has at least five vertices and remains connected on deletion of any three or fewer vertices.

Fix an embedding of a connected nonplanar graph $G$ in $\mathbb T^2=\R^2/\Z^2$. The embedding is cellular. Indeed, an essential boundary circle of a closed regular neighbourhood of $G$ would give, on cutting, a cylinder containing $G$. If every boundary circle bounds a disc, none of these discs can contain the neighbourhood, by nonplanarity. Thus the discs are precisely the complementary regions of the neighbourhood.

The class of an oriented closed curve is the displacement of a lift, and the algebraic intersection number of curves of classes $X,Y$ is $[X,Y]=\det(X,Y)$. For $Y\in\Z^2$ write $\rho(Y)$ for the minimum number of intersections with $G$, counted with multiplicity, of a closed curve of class $Y$ meeting $G$ in finitely many points. We may move an intersection in the interior of an edge along the edge to an end. Thus the minimum can be attained by a curve meeting $G$ only in vertices. We call such a curve \emph{shortest} in its class.

A family of disjoint oriented cycles of total class $X$ satisfies $[X,Y]\le\rho(Y)$, since each visit of a shortest curve to a vertex contributes at most one to the intersection number. We use the following result in determinant coordinates, so that $X=(x_1,x_2)$ corresponds to $(-x_2,x_1)$ in the scalar product of~\cite[(10)]{Sch92}.

\begin{theorem}[Schrijver~{\cite[Theorems~1, 2 and~6]{Sch92}}]\label{thm:schrijver}
The polygon $\cP=\cP(G)$ is a centrally symmetric lattice polygon with the origin in its interior and
\[
 \max_{X\in\cP}[X,Y]=\rho(Y)\qquad(Y\in\Z^2).
\]
For $k\ge1$ and $a\in\Z^2$ primitive, $ka\in\cP$ if and only if $G$ contains $k$ disjoint cycles of class $a$.
\end{theorem}

Indeed, the minimum intersection number of a simple closed curve of primitive class $a$ with a curve of class $Y$ is $|[a,Y]|$. Thus the inequalities defining the polygon in~\cite{Sch92} give the cycle assertion, and every vertex of that polygon is attained by a family of cycles. This identifies it with the convex hull in the introduction.

Fix an edge $AB$ of $\cP$. Choose the primitive vector $\Gamma$ parallel to it for which $[X,\Gamma]$ is maximized there, and order the ends so that
\begin{equation}\label{eq:edge}
 A=ka,\quad B=\ell b,\quad A-B=d\Gamma,\quad
 [A,\Gamma]=[B,\Gamma]=N=\rho(\Gamma),
\end{equation}
where $a,b$ are primitive and $k,\ell,d$ are positive integers. Reversing the orientation and replacing $\Gamma$ by $-\Gamma$ exchanges the ends.

\begin{lemma}\label{lem:cut}
A shortest curve $S$ of class $\Gamma$ visits $N$ distinct vertices and $N$ distinct faces and can be drawn simple. Every family of disjoint oriented cycles with total class on $AB$ crosses $S$ in the same direction at all $N$ vertices.
\end{lemma}
\begin{proof}
Two visits to a vertex, or two passages through a face, would split $S$ into closed curves of classes $Y_1,Y_2$ meeting $G$ respectively $N_1,N_2>0$ times, with $Y_1+Y_2=\Gamma$ and $N_1+N_2=N$. In a face use two oppositely directed copies of a joining arc. Equality in
\[
 N=[A,Y_1]+[A,Y_2]\le \rho(Y_1)+\rho(Y_2)\le N
\]
gives $[A,Y_i]=N_i$. Likewise $[B,Y_i]=N_i$, whence $[\Gamma,Y_i]=0$. Both $Y_i$ are positive integral multiples of $\Gamma$, contrary to primitivity. We can now use simple arcs in the faces. The last assertion follows since all $N$ contributions to the intersection number must be $+1$.
\end{proof}

Cut along $S$ and unroll the resulting cylinder to a strip. Choose $T\in\Z^2$ with $[T,\Gamma]=1$, adding a multiple of $\Gamma$ so that $0\le\sigma=[A,T]<N$. The right side of the strip is the translate of its left side by $T$. In the basis $T,\Gamma$ we have
\begin{equation}\label{eq:coordinates}
 A=NT-\sigma\Gamma,\qquad B=NT-(\sigma+d)\Gamma,\qquad
 k=\gcd(N,\sigma),\quad \ell=\gcd(N,\sigma+d).
\end{equation}

Choose $k$ disjoint cycles of class $a$. Their lifts are doubly infinite paths, which we denote by $Z_i$ in consecutive order, $i\in\Z$. We draw them running to the right and number them from top to bottom, in the direction of $\Gamma$. Each crosses each lift of $S$ once. Indeed, its ends lie on opposite sides of that lift and all crossings have the same sign. A translation by $V$ increases the index by $[A,V]$, the signed number of paths crossed between a face and its translate. In particular $\Gamma$ increases it by $N$, and two paths project to the same cycle precisely when their indices agree modulo $k$.

Write $L_i,R_i$ for the intersections of $Z_i$ with the two sides, $P_i=Z_i[L_i,R_i]$ for its part in the strip, and $L[i],R[i]$ for the faces along the two sides between indices $i$ and $i+1$. We distinguish the pieces of a face separated by a cut. Since $R_i=L_{i-\sigma}+T$, gluing identifies $R_i$ with $L_{i-\sigma}$ modulo $N$.

A family of disjoint oriented cycles of class $X$ defines a height $h_X$ on the faces in the universal cover. From a fixed face count signed crossings with the lifts of the cycles, counting $+1$ on crossing a rightward path from above. The count is independent of the route since the incoming and outgoing degrees agree at each vertex. It satisfies
\[
 h_X(F+V)=h_X(F)+[X,V].
\]
The heights in the corners at any vertex differ by at most one, by disjointness. Here a corner is a sector between consecutive incident edges. A \emph{radial walk} of length $s$ is a sequence $F_0,v_1,F_1,\ldots,v_s,F_s$ in which $v_i$ is incident with both neighbouring faces. Write $\dist$ for the distance in these steps, using only the corners on the indicated side of a cut. Thus $h_X$ is $1$-Lipschitz for $\dist$.

Normalize the heights of the chosen family and of a family of $\ell$ cycles of class $b$ to agree on the left. By \Cref{lem:cut} and \eqref{eq:coordinates},
\begin{equation}\label{eq:height}
 h_A(L[i])=h_B(L[i])=i,\qquad h_A(R[j])=j,\qquad h_B(R[j])=j+d.
\end{equation}
In particular, the second family joins $L_i$ to $R_{i-d}$. The two heights give the following bound within the strip.
\begin{equation}\label{eq:distance}
 \dist(L[i],R[j])\ \ge\ \max\{|j-i|,|j-i+d|\}.
\end{equation}

More generally, disjoint paths joining $L_i$ to $R_{i-t}$, invariant as a family under translation by $\Gamma$, give a permutation $i\mapsto i-\sigma-t$ modulo $N$. Each orbit of length $s$ gives a cycle of class $sT-s(\sigma+t)\Gamma/N$, as seen by lifting its successive paths to adjacent strips. Thus they give exactly $\gcd(N,\sigma+t)$ cycles of total class $A-t\Gamma$.

\section{Tutte linkages in a disc}\label{sec:disc}

Let $K$ be a graph drawn in a closed disc $\Delta$, meeting $\partial\Delta$ only in vertices, called \emph{terminals}. A \emph{linkage} for a partition $\pi$ of the terminals into pairs and singletons consists of disjoint paths joining the prescribed pairs, together with a trivial path at each singleton. We identify a linkage with its union. Write
\[
 \lambda(\pi)=\#\{\text{singletons}\}+\#\{\text{pairs consecutive on }\partial\Delta\}.
\]
For instance, if $p_1,\ldots,p_s,q_s,\ldots,q_1$ occur in this cyclic order, the pairs $p_iq_i$ form a \emph{parallel} pairing. We may insert a singleton between $p_1,q_1$ and one between $p_s,q_s$ and still have $\lambda\le2$.

For $P\subseteq K$, a $P$-bridge is either an unused edge with both ends in $P$, or a component of $K-V(P)$ together with all edges from it to $P$ and their ends. The latter bridges are \emph{nontrivial}, and the vertices of the component are their \emph{inner vertices}. The vertices of a bridge in $P$ are its \emph{attachments}. Following~\cite{TYZ05,Oze14}, $P$ is a \emph{Tutte subgraph} if each bridge has at most three attachments. It is \emph{$W$-Tutte} if, in addition, bridges containing edges of $W$ have at most two attachments. We apply the same terminology to paths, cycles and linkages.

A boundary arc $\tau$ is the open arc between two successive terminals. Write $K_\tau$ for the vertices and edges incident with the face in $\Delta$ containing $\tau$. A nontrivial bridge with an inner vertex incident with this face has an edge in $K_\tau$ unless that vertex is isolated.

\begin{theorem}\label{thm:disc}
If $K$ has a linkage for $\pi$ and $\lambda(\pi)\le3$, it has a Tutte linkage for $\pi$. It can be chosen $K_\tau$-Tutte for every boundary arc $\tau$ whose ends form a pair of $\pi$.
\end{theorem}

We first explain why the bound of three on the number of attachments will suffice. When cutting along a curve through vertices, we make a separate terminal for each copy on the boundary. A copy unused by the paths is a singleton. If two paths end at one copy we split it into two consecutive terminals, distributing incident edges in their circular order between them. We can also prolong a path to the boundary by a pendant edge. These operations are undone on gluing.

\begin{lemma}\label{lem:cover}
Suppose that a disc is obtained by cutting a $4$-connected nonplanar simple graph $G$ on the torus along curves meeting it only at vertices. If a Tutte linkage in the disc glues to a nonempty union of disjoint cycles, these cycles form a $2$-factor.
\end{lemma}
\begin{proof}
Let $M$ consist of the inner vertices of a nontrivial bridge. They are interior to the disc and all their incident edges are present. Their images in $G$ therefore have at most three external neighbours, all images of attachments. By $4$-connectivity these neighbours exhaust the complement of the image of $M$. Since a cycle has at least three vertices, there are exactly three, with distinct preimages among the attachments. The paths divide the disc into discs. The bridge lies in one of these with its three attachments on the boundary. Adding the edges among the three vertices on the outside would give a planar drawing of $G$.
\end{proof}

The argument for \Cref{thm:disc} uses four planar results. We record their precise forms together. In a connected plane graph the boundary walk of the unbounded face is the \emph{outer walk}. In a $2$-connected graph it is a cycle. Occurrences of a vertex on a facial walk are distinguished by their corners. Paths joining two interlacing pairs of corners must meet, by applying the Jordan curve theorem on the boundary of a small regular neighbourhood. This also applies when two corners belong to the same vertex.

\begin{lemma}\label{lem:planar}
Let $H$ be a connected plane graph with outer walk $C$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.5em]
\item\label{pl:one} If $x\in V(C)$, $y\ne x$ and there is an $xy$-path through an edge $e$ of $C$, there is a $C$-Tutte $xy$-path through $e$ \textup{(Thomassen~\cite{Tho83}, see also~\cite{CN86} and~\cite[Theorem~2(I)]{Oze14})}.
\item\label{pl:two} If $H$ is $2$-connected and $W$ is one of the two $xy$-arcs of $C$, there is a $W$-Tutte $xy$-path through any two prescribed edges of $W$ \textup{\cite[(2.6)]{TY94}}.
\item\label{pl:three} If $H$ is $2$-connected there is a $C$-Tutte cycle through any three prescribed edges of $C$ \textup{\cite[(2.7)]{TY94}}.
\item\label{pl:avoid} Let $Q$ be a path on the outer face and let $R$ consist of at most two vertices of $C$ off $Q$. There is a path $Q'$ in $H-R$ with the same ends as $Q$ such that $Q'\cup R$ is $Q$-Tutte in $H$ \textup{\cite[(2.4)]{TY94}}.
\end{enumerate}
\end{lemma}

Here and below a set of vertices in a union denotes the edgeless graph on that set. We will use two consequences of the block decomposition.

\begin{corollary}\label{cor:block}
In \Cref{lem:planar}\,\ref{pl:three} it suffices that the three edges lie in a common $2$-connected block. Also, if $W$ is a portion of the outer walk from $x$ to $y\ne x$ and at most two vertices of $W$ are marked, there is a $W$-Tutte $xy$-path such that each marked vertex lies on it or in a bridge with just one attachment.
\end{corollary}
\begin{proof}
For the cycle assertion apply \ref{pl:three} in the indicated block. For the path assertion take the chain of blocks between $x$ and $y$ in the block-cutvertex tree. On deleting excursions off this chain, $W$ becomes a simple path consisting of an outer arc of each block, or the block itself for a single edge. Move each mark off the chain to the vertex at which its excursion starts and ends. Apply \ref{pl:two} in each $2$-connected block, prescribing edges of its arc incident with the interior marks. A single edge is taken as it stands, as is an arc of just one edge. Concatenate the paths.

In both arguments a component off the chosen block or chain has a unique neighbour there. If the neighbour is selected, the component gives a bridge with one attachment. Otherwise it enlarges a bridge without changing its attachments. A component met by the specified outer walk has its neighbour on the corresponding outer arc or cycle, so in the latter case the enlarged bridge already meets that arc or cycle in an edge. This proves both bounds.
\end{proof}

The induction adds one path while keeping the paths already chosen. Suppose $a,b$ are consecutive terminals and $Q$ is an $ab$-path bounding, with the arc $ab$ of the disc, a region empty of the graph. Let $L$ be the union of the components of $K-V(Q)$ containing other terminals. Suppose $P$ is a Tutte linkage in $L$, with the additional property that it is $L_{\tau}$-Tutte for the boundary arc $\tau$ of $L$ containing $a,b$. We assume that there are at least two terminals left in $L$.

For an edge $e$ between $L$ and $Q$ put $A(e)=\{r\}$ if its end in $L$ is a vertex $r$ of $P$. Otherwise take for $A(e)$ the attachments of the $P$-bridge of $L$ containing that end. The bridge meets $L_\tau$ and its component in $L$ contains a terminal, so $1\le |A(e)|\le2$. Group together all edges with $A(e)=\{r\}$ for each $r$. For the remaining edges use one group for each bridge with two attachments. Order the edges along $Q$ from $a$ to $b$, breaking ties by the order in the disc. See \Cref{fig:extend}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95]
 \draw (0,0) ellipse (4 and 2.4);
 \coordinate (a) at (215:4 and 2.4);
 \coordinate (b) at (325:4 and 2.4);
 \coordinate (s1) at (-2.6,-1.12);
 \coordinate (t1) at (-1.7,-0.98);
 \coordinate (s2) at (-0.3,-0.9);
 \coordinate (t2) at (0.9,-0.9);
 \coordinate (x1) at (1.35,-0.93);
 \coordinate (x2) at (1.85,-0.98);
 \coordinate (s3) at (2.4,-1.07);
 \coordinate (r1) at (-2.2,0.5);
 \coordinate (r2) at (-0.4,0.76);
 \coordinate (r3) at (0.9,0.74);
 \coordinate (r4) at (2.4,0.48);
 \draw[very thick] plot[smooth] coordinates {(a) (s1) (t1) (s2) (t2) (x1) (x2) (s3) (b)};
 \draw[very thick] plot[smooth] coordinates {(-4,0) (r1) (r2) (r3) (r4) (4,0)};
 \fill[gray!35] (-2.15,-0.2) ellipse (0.4 and 0.28);
 \draw (r1) -- (-2.15,0.08);
 \draw (-2.4,-0.4) -- (s1);
 \draw (-1.95,-0.42) -- (t1);
 \fill[gray!35] (0.3,-0.05) ellipse (0.65 and 0.3);
 \draw (r2) -- (-0.1,0.2);
 \draw (r3) -- (0.7,0.2);
 \draw (0,-0.32) -- (s2);
 \draw (0.6,-0.32) -- (t2);
 \draw (r4) -- (s3);
 \fill[gray!35] (1.6,-0.6) ellipse (0.28 and 0.16);
 \draw (1.45,-0.72) -- (x1);
 \draw (1.75,-0.73) -- (x2);
 \foreach \v in {a,b,s1,t1,s2,t2,x1,x2,s3,r1,r2,r3,r4} \fill (\v) circle (1.6pt);
 \fill (-4,0) circle (1.6pt);
 \fill (4,0) circle (1.6pt);
 \node[below left] at (a) {$a$};
 \node[below right] at (b) {$b$};
 \node[below] at (s1) {$s_1$};
 \node[below] at (t1) {$t_1$};
 \node[below] at (s2) {$s_2$};
 \node[below] at (t2) {$t_2$};
 \node[below] at (s3) {$s_3{=}t_3$};

 \node at (-3.1,-0.75) {$Q$};
 \node at (-3.2,0.6) {$P$};
 \node at (0,1.6) {$L$};
\end{tikzpicture}
\caption{The path $Q$ and three groups of edges from $L$ to $Q$. The first two groups meet bridges of $P$ with one and two attachments, respectively. The small shaded bridge on the right meets only $Q$.}
\label{fig:extend}
\end{figure}

\begin{lemma}\label{lem:extend}
In this situation $P$ extends to a $Q$-Tutte linkage $P\cup Q'$ by adding an $ab$-path. Bridges of $P$ in $L$ having no inner vertex adjacent to $Q$ remain unchanged. Each group occupies a consecutive interval of the ordered edges. Write $Q_i=Q[s_i,t_i]$ for the span on $Q$ of group $i$, and $A_i$ for its attachment set.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.5em]
\item\label{ext:mark} We may require $Q'$ to contain one specified vertex of $Q$ unless it is internal to a $Q_i$ with $|A_i|=2$.
\item\label{ext:end} If $L$ is connected and $|A_1|=1$, we may require the linkage to be $K_{\tau_a}$-Tutte for the boundary arc $\tau_a$ immediately preceding $a$. The symmetric assertion holds at $b$ for the last group.
\end{enumerate}
Both ends can be treated when their groups are distinct. A vertex as in \ref{ext:mark} can be retained at the same time if it is not internal to a span treated in \ref{ext:end}.
\end{lemma}
\begin{proof}
Join the $L$-ends of two edges in a group by a path inside their bridge, or through their unique attachment $r$ in the case of a singleton attachment set. The path meets $P$ at most at $r$. Together with the two edges and the intervening part of $Q$ it encloses no terminal of $L$. An intervening edge of another group could be continued in $L$ to an attachment different from $r$ and thence along $P$ to a terminal avoiding $r$. This would cross the enclosing curve. For coincident ends on $Q$ use the order of the corners, separating the ends on a nearby parallel arc. This proves consecutiveness. Likewise a bridge of $L\cup Q$ attached only to $Q$ cannot straddle the end of an edge to $L$, since that edge continues to a terminal in $L$.

The spans $Q_i$ therefore have disjoint interiors. Subdivide $Q$ into these spans and the intervening paths, including the initial and final paths. Assign each bridge attached only to $Q$ to a part containing all its attachments. In each part include these bridges. For a span $Q_i$ also include its group of edges, the bridges of $P$ in $L$ incident with the group at inner vertices, and the vertices $A_i$. In this plane subgraph $Q_i$ and $A_i$ lie on the outer face. Indeed, points of $A_i$ can be led out along $P$ to the boundary, using opposite directions if two of them are on one path. We replace each part by a path with the same ends as follows.

On an intervening path use \Cref{lem:planar}\,\ref{pl:one}, prescribing an edge incident with the marked vertex if needed. On a span with two attachments use \Cref{lem:planar}\,\ref{pl:avoid} with $R=A_i$. If $A_i=\{r\}$, add $rs_i,rt_i$ on the outside so that they bound the outer face with $Q_i$. Take a Tutte cycle through both edges and a prescribed edge of $Q_i$ by \Cref{cor:block}, and remove $r$. This permits a mark anywhere on this span. When adding an edge already present we first remove the original and restore it as a trivial bridge. A part of length zero needs only its one vertex, since everything else there has at most that vertex and $A_i$ as attachments.

The subgraphs just used intersect only at vertices of $P$ or subdivision vertices retained on $Q'$. Thus each new nontrivial bridge has all its attachments in one of the local problems. It has at most three, and at most two if it contains an edge of $Q$. All bridges specified in the statement are unchanged.

For the assertion at $a$, read the outer walk of $L$ along $\tau$ starting at the terminal preceding $a$. The edges to $Q$ occur on this walk in the same order as on $Q$, by planarity. The face at $\tau_a$ follows the walk up to the first such edge, follows that edge to $s_1$, and on the $Q$ side can meet only $Q[a,s_1]$ and its assigned bridges. Indeed the first edge continued through $L$ to a terminal separates the rest of $Q$ from $\tau_a$. Any bridge of $P$ met before this first edge that also sends an edge to $Q$ belongs to the first group. Otherwise a path through its inner vertices to that later edge separates the $L$-end of the first edge from all terminals, whereas it can reach a terminal through the unique attachment of the first group and along $P$.

Write $A_1=\{r\}$. If $s_1\ne t_1$, add only $rt_1$, leading it out along $P$ towards a terminal other than the one preceding $a$, then around the boundary on the side away from $a$. This leaves both $Q_1$ and the portion incident with $\tau_a$ on the outer face. Apply \Cref{lem:planar}\,\ref{pl:one} from $r$ to $s_1$ through $rt_1$ and delete $r$. If $s_1=t_1$ there are only two possible attachments. Together with the outer-walk bound on the initial path and the $L_\tau$-Tutte property in $L$ this proves \ref{ext:end}. Only the first span was changed, which also proves the compatibility assertions.
\end{proof}

We describe how to choose $Q$ when a linkage is given. In the component containing the path for a consecutive pair $ab$, follow the outer walk facing the arc $ab$, deleting excursions at cut vertices as in \Cref{cor:block}. The resulting simple path $Q$ can replace the given $ab$-path, which separates all the other paths from this part of the outer walk. On the side facing $ab$ the deleted parts attach at single vertices of $Q$. Temporarily remove them and any components without terminals on that side. On restoration a part at a retained vertex gives a bridge with one attachment, and a part at an omitted vertex adds no attachment to its bridge. In the latter case the bridge contains an edge of $Q$. Thus the $Q$-Tutte bound gives the bound for the original boundary arc.

\begin{proof}[Proof of \Cref{thm:disc}]
Replace each singleton by a pair by adding a neighbouring terminal of degree one joined to it. This preserves $\lambda$, and the forced edge can be removed at the end. Discard components without terminals. Draw disjoint chords for the pairs, possible by the given linkage. The regions of the disc form a tree under adjacency across chords. For two or more chords its leaves correspond to consecutive pairs.

Induct on the number of chords. The empty case is immediate. For one chord use \Cref{lem:planar}\,\ref{pl:one} with an edge on the simple outer path just described. If the tree is a claw, the terminals occur in the order $a_1,b_1,a_2,b_2,a_3,b_3$ with pairs $a_ib_i$. Add the three edges $b_ia_{i+1}$ cyclically along the boundary. They lie in a common block since they complete the given linkage to a cycle. By \Cref{cor:block} take a cycle through them which is Tutte with respect to the outer walk. Its six terminals occur in boundary order up to reversal. Removing the three edges gives the desired linkage, since the arcs from $a_i$ to $b_i$ still face the outside.

Every other tree with at most three leaves and at least two edges has a leaf whose neighbour has degree two. Choose its pair $ab$ and take $Q$ as above. Deleting this leaf makes its neighbour a leaf, so the arc of $L$ facing $Q$ is now the arc of a consecutive pair. Induction gives precisely the hypothesis of \Cref{lem:extend}. Extend the linkage. Every other required boundary arc is separated from $Q$ by its own path of the retained linkage. Its nontrivial bridges are therefore unchanged. Restoring the deleted parts proves the assertion.
\end{proof}

\section{Spanning families of disjoint cycles}\label{sec:factor}

We return to the notation of \Cref{sec:torus} and assume henceforth that $G$ is $4$-connected. A cut across the cylinder gives a disc. If it meets a family of paths only at vertices, and the resulting pairing has $\lambda\le3$, then \Cref{thm:disc,lem:cover} give a spanning family with the same connections. The classes are preserved, since replacements in a disc with fixed ends preserve homotopy. We first do this for $A$ and $B$, then for the lattice points between them.

\subsection{The ends of an edge}

Call an arc $V$ across the cylinder \emph{descending} if it is simple, meets the boundary only at its ends, and in going from left to right meets the graph only at vertices, decreasing $h_A$ by one at each interior vertex visited. At an initial vertex it must leave in a corner of lower height, and at a final vertex arrive in a corner of higher height. Heights are read along a lift. Write $u,v$ for the initial and final corner heights. Thus the arc meets $u-v$ vertices in its interior. It starts in $L[u]$ or at $L_{u+1}$ and ends in $R[v]$ or at $R_v$.

\begin{lemma}\label{lem:descend}
For every shortest $S$ of class $\Gamma$ there is a descending arc. If $\rho(\Gamma)$ is maximal among the values for the edges of $\cP$ and $k<N$, we can require $u-v\le N-k$.
\end{lemma}
\begin{proof}
Choose coordinates with $a=(1,0)$ and write $\Gamma=(s,r)$, so $N=kr$. At the other edge incident with $A$, take the primitive direction $\Gamma'=(p,-q)$ for which $[X,\Gamma']$ is \emph{minimized} on this edge. Then
\[
 \rho(\Gamma')=kq,\qquad
 \delta=[\Gamma',\Gamma]=pr+qs>0,
\]
where positivity follows from $[B,\Gamma']>[A,\Gamma']$. A simple shortest curve in class $\Gamma'$ exists by \Cref{lem:cut} with the orientation reversed. Since $[A,\Gamma']=-kq$, it descends at every vertex.

Arrange the two curves to meet finitely often and follow a lift of the second curve. Number the lifts of $S$ by $S_j=S_0+jT$. The first encounters with $S_j$ occur in increasing order of $j$, because the lift comes from arbitrarily negative strips. The first encounter with $S_{j+\delta}$ is one period after that with $S_j$. Before the first encounter with $S_{j+1}$ take the subarc from the last encounter with $S_j$. These subarcs have disjoint interiors, so one of $\delta$ successive ones has at most $kq/\delta$ interior visits to vertices. It projects to a simple arc in the cylinder since the second curve is simple. At a shared vertex the direction of descent gives exactly the required end corner.

Under the additional hypotheses $q\le r$ and $r\ge2$. If $\delta\ge2$ then $kq/\delta\le N/2\le N-k$. If $\delta=1$ then $q=r$ would imply $r\mid\delta$, so $kq\le k(r-1)=N-k$.
\end{proof}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=.57cm,font=\small]
 \fill[black!7] (0,-4.5)--(7,-2.5)--(7,-8.5)--(0,-10.5)--cycle;
 \foreach \i in {3,...,10}{
  \draw[black!40] (0,-\i)--(7,-\i);
  \fill (0,-\i) circle (1.35pt) (7,-\i) circle (1.35pt);
 }
 \foreach \i in {5,...,8}{
  \draw[thick] (0,-\i) node[left] {$L_{\i}$}--(7,-\i) node[right] {$R_{\i}$};
 }
 \foreach \i in {3,4}{
  \pgfmathsetmacro{\xx}{(4.5-\i)*3.5}
  \pgfmathtruncatemacro{\jj}{\i+6}
  \draw[thick] (\xx,-\i) node[above left] {$p_{\i}$}--(7,-\i) node[right] {$q_{\i}$};
  \draw[thick] (0,-\jj) node[left] {$p_{\jj}$}--(\xx,-\jj) node[below right] {$q_{\jj}$};
  \fill (\xx,-\i) circle (1.8pt) (\xx,-\jj) circle (1.8pt);
 }
 \draw (0,-2.3)--(0,-10.8) (7,-2.3)--(7,-10.8);
 \draw[densely dashed,thick] (0,-4.5)--(7,-2.5) node[above right] {$V$}
 (0,-10.5) node[below left] {$V+\Gamma$}--(7,-8.5);
\end{tikzpicture}
\caption{A descending arc with $N=6$, $u=4$, $v=2$. In the shaded disc the paths are indexed from $3$ to $10$. The four paths $P_5,\ldots,P_8$ run across the entire strip.}
\label{fig:strip}
\end{figure}

The disc between $V$ and $V+\Gamma$ has two boundary chains from the right end of $V$ to the left end of $V+\Gamma$. Along one the heights increase from $v$ through $u$ to $u+N$, along the other from $v$ through $v+N$ to $u+N$. On each chain the step from $i-1$ to $i$ cuts $Z_i$. Denote the corresponding terminals by $p_i$ and $q_i$, respectively. Each piece of a $Z_i$ has both ends of the same index, so the pairing is
\begin{equation}\label{eq:parallel}
 p_iq_i\quad(v<i\le u+N), \qquad
 p_i=L_i,\quad q_i=R_i\quad\text{if }u<i\le v+N .
\end{equation}
In particular the second range consists of whole paths $P_i$ (\Cref{fig:strip}). If $V$ starts at $L_{u+1}$, its unused copy at the far end of the first chain is a singleton between $p_{u+N}$ and $q_{u+N}$. Indeed, on the unused side all corners have the lower height. At $R_v$ the unused copy similarly lies between $q_{v+1}$ and $p_{v+1}$. This accounts for both ends even if they project to the same vertex. The pairing has $\lambda\le2$, so the opening observation of this section proves \Cref{thm:spanning} at $A$, and by symmetry at $B$.

\subsection{Lattice points between the ends}

Fix an integer $t$ with $0<t<d$. We want to realize $A-t\Gamma$ by paths joining $L_i$ to $R_{i-t}$. At each boundary vertex add a short pendant edge to the boundary, moving the original vertex just inside. Keep the names of the terminals and boundary faces. This preserves the radial distances between the old faces, since all the old corners at each vertex are still incident with it. On faces of the strip put
\begin{align}
 f(F)&=\min_i\{i+\dist(L[i],F)\},&
 g(F)&=\min_j\{j+t+\dist(R[j],F)\},\label{eq:fg}\\
 h(F)&=\min\{f(F),g(F)\}.\nonumber
\end{align}
The minima exist since $f\ge h_B$ and $g\ge h_A+t$ by \eqref{eq:height} and the Lipschitz inequalities. All three functions are integer valued, $1$-Lipschitz, and increase by $N$ under $\Gamma$. The strict inequalities $0<t<d$ give
\begin{equation}\label{eq:sides}
 f(L[i])=i<g(L[i]),\qquad g(R[j])=j+t<f(R[j]).
\end{equation}

In the following argument, connectivity of faces means connectivity by common edges. Write $E^-,E^+$ for the ends of the strip in the directions of $-\Gamma,\Gamma$, respectively. For every integer $s$ the faces sufficiently far towards $E^-$ have $h<s$, and those sufficiently far towards $E^+$ have $h\ge s$, by periodicity and finiteness modulo $\Gamma$. Let $U_s$ consist of the faces joined to $E^+$ through faces of height at least $s$.

\begin{lemma}\label{lem:contours}
The edges separating $U_s$ from its complement form a path $\Lambda_s$ from $L_s$ to $R_{s-t}$. The paths are disjoint and $\Lambda_{s+N}=\Lambda_s+\Gamma$.
\end{lemma}
\begin{proof}
Every face with $h<s$ is connected to $E^-$ through such faces. Indeed, if $h(F)=f(F)$, follow a shortest radial walk to a minimizing $L[i]$ in \eqref{eq:fg}. Both $f$ and $h$ decrease by one per step, since the total decrease equals the length. At each step every corner of the intervening vertex has height less than $s$, so we can go around the vertex through edge-adjacent faces. Continue along the left side to $E^-$. The same argument uses the right side if $h(F)=g(F)$. Every component of $\{h\ge s\}$ other than $U_s$ is adjacent to a lower face. Hence the complement of $U_s$ is connected too.

An interior vertex incident with four or more separating edges would have alternating corners in these two connected sets. Joining opposite corners outside a small neighbourhood of the vertex would violate planarity. Thus the separating edges have degree zero or two there. On each side of the strip every boundary face of height at least $s$ belongs to $U_s$, by following the side to $E^+$. By \eqref{eq:sides} the only ends are $L_s$ and $R_{s-t}$. There are finitely many separating edges, and a cycle of them would enclose faces cut off from their respective end. This gives the asserted path.

The faces across any of its edges have values $s$ and $s-1$, since a face adjacent to $U_s$ but outside it has height below $s$. No two levels can meet at a vertex since its corner heights differ by at most one. Translation gives the last assertion.
\end{proof}

We next find an arc across the cylinder which rises to a single maximum and then descends. Its two parts will be shortest radial walks for the two minima in \eqref{eq:fg}. For this it is important where the minima agree.

\begin{lemma}\label{lem:equal}
Some face $F_0$ satisfies $f(F_0)=g(F_0)=c$ and belongs to $U_c$.
\end{lemma}
\begin{proof}
Since $f-g$ is periodic, the edges separating $f<g$ from $f\ge g$ descend to the cylinder. They have even degrees and separate its two boundary circles by \eqref{eq:sides}. A transverse arc between the circles crosses them an odd number of times. Decomposing them into cycles therefore gives an essential cycle.

Along a lift of this cycle oriented towards $E^+$ let $M(w)$ be the minimum corner height at $w$. It changes by at most one along an edge and increases by $N$ in a period. Fix an integer $c$ and take the last edge $uv$ at which $M$ goes from $c-1$ to $c$. Both incident faces have height $c$. At $u$ some corner has $f<g$, so the minimum of $f$ there is at most the minimum of $g$, since the values of $g$ differ by at most one. Thus the minimum of $f$ at $u$ is $c-1$. On the face $F_0$ at $uv$ with $f\ge g$ we have $c\le g\le f\le c$. All corners at $v$ and at subsequent vertices have height at least $c$. Going around these vertices connects $F_0$ to $E^+$ as required.
\end{proof}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \fill[black!7] (0,0)--(3,1)--(7,.3)--(7,-2.45)--(3,-1.75)--(0,-2.75)--cycle;
 \draw[thick] (0,0) node[left] {$a_0$}--(0,-2.75) node[left] {$a_0+N$};
 \draw[thick] (7,.3) node[right] {$b_0$}--(7,-2.45) node[right] {$b_0+N$};
 \draw[thick,dashed] (0,0)--(3,1) node[above] {$c$}--(7,.3)
 (0,-2.75)--(3,-1.75) node[below] {$c+N$}--(7,-2.45);
 \node at (1.25,.89) {$V$};
 \node at (5.3,-2.58) {$V+\Gamma$};
 \foreach \x/\y in {1/.333,2/.667,4/.825,5/.65,6/.475}{
  \fill (\x,\y) circle(1.45pt) (\x,{\y-2.75}) circle(1.45pt);
 }
\end{tikzpicture}
\caption{Heights along the boundary after cutting at $V$. The two crossings next to the maximum $c+N$ belong to one path in the disc. Those next to $c$ cannot also be paired.}
\label{fig:peak}
\end{figure}

\spanningThm*
\begin{proof}
It remains to treat $A-t\Gamma$. From $F_0$ in \Cref{lem:equal} take minimizing radial walks $W_L,W_R$ to the two sides for $f,g$, respectively. Along each walk $h$ decreases by one per step and agrees with the corresponding function. In a step from $s$ to $s-1$ the first face belongs to $U_s$. This holds initially by the choice of $F_0$. At subsequent steps go around the vertex of the preceding step, whose corners have height at least $s$, to the preceding face in $U_{s+1}$. Thus each step crosses $\Lambda_s$ at its vertex.

The left walk cannot descend at the original vertex of $R_j$, where $f\ge j+d-1\ge j+t$ and $h\le j+t$. Similarly the right walk cannot descend at the original vertex of $L_i$, where $g\ge i+t-1\ge i$ and $h\le i$. Stop a walk as soon as it reaches a face along its own side. If it encounters the original vertex of a pendant edge on that side, it may descend directly into the lower of the two adjacent boundary faces. These faces cannot lie on the opposite walk by \eqref{eq:sides}.

We give the details ensuring that the two walks yield a simple arc on the cylinder. Remove repeated projected faces on each walk by translating the later part to the earlier occurrence. At a repeated projected vertex join the first higher corner directly to the translated later lower corner. This is still a descent by one, since the two corner heights at a descending step determine the full range there. Translations add the same constant to all three functions. Of the projected faces or vertices common to the resulting walks, choose one minimizing the total length of the two remaining portions to the sides. Align the lifts there. The remaining portions have no further common projection.

At a common face the two minima agree, and the face still belongs to $U_c$ for its height $c$, by the preceding argument along the discarded portion. At a common vertex $w$ the two descents have the same levels $c,c-1$. Join their two lower corners through $w$. If they belong to the same face use that face instead. Otherwise both edges of $\Lambda_c$ at $w$ lie on the side of this joining arc containing the corners in $U_c$, since the other two corners are outside $U_c$ and the path has degree two there. This is the side towards $E^+$, as the remaining portions only visit faces of height at most $c-1$. Drawing the connections inside the faces now gives a simple arc $V$ on the cylinder.

Cut along $V$ as in \Cref{fig:peak}. At a common vertex split the copy on $V$ incident with both edges of $\Lambda_c$ into two consecutive terminals. Pair its unused copy on $V+\Gamma$ with a new pendant terminal. We may thus count a rise and fall at $w$, just as at a common face. If $a_0,b_0$ are the heights on the two sides at the ends of $V$, the terminal labels, given by the indices of the paths cut, are the integer levels crossed in the succession
\[
 a_0\ \nearrow\ c\ \searrow\ b_0\ \nearrow\ b_0+N\
 \nearrow\ c+N\ \searrow\ a_0+N\ \searrow\ a_0 .
\]
The split terminals have label $c$, and the forced pair has label $c+N$. A pendant edge cut off at either side of the strip simply forms a pair. All other cuts cross a single path, so each path piece joins equal labels.

A consecutive pair can occur only at a change of direction. If both portions have positive length there are four such changes. The only two occurrences of the largest label $c+N$ must be paired. The two terminals at the lower maximum $c$ cannot also be paired. In the common-face case gluing these two pairs would give a closed component of the paths in the cylinder. At a split vertex such a pairing would close a subpath of the simple path $\Lambda_c$. If a portion is empty, merging consecutive increases or decreases gives at most three changes directly. Thus $\lambda\le3$.

Apply \Cref{thm:disc,lem:cover} and undo the cuts and the pendant edges. By \Cref{lem:contours} the connections are $L_iR_{i-t}$. The orbit calculation following \eqref{eq:distance} gives the required number of cycles and their common class.
\end{proof}

\section{Joining cycles in a disc}\label{sec:joining}

For the rest of the paper fix an edge $AB$ for which $N$ in \eqref{eq:edge} is as large as possible. If $G$ has no Hamilton cycle then by \Cref{thm:spanning} the edge contains no primitive lattice point. Thus $k,\ell\ge2$. Moreover $k$ and $\ell$ cannot both equal $N$. Indeed, \eqref{eq:coordinates} would give $\sigma=0$ and $N\mid d$, making $A-\Gamma=NT-\Gamma$ a primitive point of $AB$. After exchanging ends if necessary we can therefore take $k<N$.

Take a $2$-factor $\cC$ of $k$ cycles of class $a$ and a descending arc given by \Cref{lem:descend}. The disc in \eqref{eq:parallel} contains at least $k$ consecutive whole paths $P_i$. Any $k$ consecutive ones represent the $k$ different cycles of $\cC$. To join them we need the pairing of \Cref{fig:join} within a longer parallel pairing. The resulting pairing can have four consecutive pairs. Here we use the existence of the original parallel paths.

\subsection{Two pairings of the same terminals}

For $p_1,\ldots,p_s,q_s,\ldots,q_1$ in boundary order, consider the two pairings
\begin{equation}\label{eq:pairings}
 \begin{aligned}
 \pi&=\{p_iq_i:1\le i\le s\},\\
 \pi'&=\{p_1p_2,q_{s-1}q_s\}\ \cup\
             \{p_{i+2}q_i:1\le i\le s-2\}
 \end{aligned}
\end{equation}
with $s\ge2$. Write $\tau,\omega$ for the arcs between $p_1,q_1$ and between $p_s,q_s$, respectively.

\begin{lemma}\label{lem:two}
If a graph $K$ in a disc admits both pairings in \eqref{eq:pairings}, it has a Tutte linkage for $\pi'$ which is $K_\tau$-Tutte and $K_\omega$-Tutte. No nontrivial bridge of this linkage has inner vertices incident with both boundary faces.
\end{lemma}
\begin{proof}
Rotate the names of the terminals by one place, writing
\[
 (a_1,\ldots,a_s)=(p_2,\ldots,p_s,q_s),\qquad
 (b_1,\ldots,b_s)=(p_1,q_1,\ldots,q_{s-1}).
\]
Now $\pi'$ pairs $a_j$ with $b_j$. The union of the two linkages connects all terminals. Indeed, after identifying each $p_j$ with $q_j$, the connections of $\pi'$ form two chains of alternating indices joined at both ends as in \Cref{fig:join}. Components without terminals have no attachments and cannot meet both boundary faces since the paths of $\pi$ separate them. Discard such components.

We give the inductive assertion for $i\ge2$ pairs $a_jb_j$ in a connected graph, with terminals $a_1,\ldots,a_i,b_i,\ldots,b_1$ in boundary order. Let $W$ be the outer walk from $a_i$ to $b_i$ facing the boundary arc between them. Besides a linkage for the pairs $a_jb_j$, suppose we have disjoint paths
\[
 D_1:b_1\ \text{to}\ b_2,\qquad
 D_j:a_{j-1}\ \text{to}\ b_{j+1}\ (2\le j<i),\qquad
 D_i:a_{i-1}\ \text{to}\ z\in W .
\]
We claim there is a Tutte linkage for the pairs $a_jb_j$ which is $W$-Tutte and $K_\tau$-Tutte, where $\tau$ is the arc $b_1b_2$. We can also mark a corner on $W$ no later than its first meeting with $D_i$ and require that its vertex belong to the linkage or to a bridge with one attachment. Alternatively, when $z=a_i$ we may require the linkage to be Tutte with respect to the face along $a_{i-1}a_i$. This last choice for $i=s$ gives the two required bounds, using the original linkage for $\pi$ as the paths $D_j$.

Take the simple outer path $Q$ from $a_i$ to $b_i$ as in the proof of \Cref{thm:disc}. Move a mark on a deleted excursion to its root. The first contacts of $D_i,D_{i-1}$ with $Q$, in their displayed directions, occur at vertices $z_0,t_0$ in this strict order on $Q$. Indeed the initial part of $D_i$ separates the part of $Q$ before $z_0$ from the start of $D_{i-1}$. A prescribed mark is no later than $z_0$. For $i\ge3$ the path $D_{i-1}$ from $a_{i-2}$ to $b_i$ separates $D_1,\ldots,D_{i-2}$ from $Q$.

All remaining terminals lie in one component $L$ of $K-V(Q)$. For $i=2$ use the remaining $a_1b_1$-path. For $i\ge3$ the paths $D_1,\ldots,D_{i-2}$ connect the remaining parallel paths in pairs of indices $1,2$ and $j-1,j+1$ for $2\le j\le i-2$, which connect all indices. Let $W'$ be the outer walk of $L$ from $a_{i-1}$ to $b_{i-1}$ facing $Q$. Write $u_0z_0$ and $z't_0$ for the two edges of first contact above. Their $L$-ends occur in this order on $W'$. No vertex of the initial portion $D'_{i-1}$ ending at $z'$ occurs on $W'$ up to $u_0$, since that would interlace with the connection from $a_{i-1}$ to $u_0$ in $D_i$.

If a vertex $v$ is marked on $Q$, choose the first edge from $Q$ to $L$ at or after $v$. For the alternative requirement choose the first edge of the whole list. In either case its $L$-end $u$ occurs no later than $u_0$ on $W'$. For $i\ge3$ apply induction in $L$ with $D_1,\ldots,D_{i-2},D'_{i-1}$ and mark $u$. The preceding separation makes this mark admissible. For $i=2$ apply \Cref{cor:block} to $W'$ marking both $u$ and the $L$-end of the last edge to $Q$. We obtain a $W'$-Tutte linkage in which the attachment set of the chosen edge has size one.

Use \Cref{lem:extend} to add the $a_ib_i$-path. A mark $v$ can be kept since, if internal to a span, it belongs to the span of the chosen edge. For the alternative requirement use \Cref{lem:extend}\,\ref{ext:end} at $a_i$. For $i\ge3$ the retained path from $a_{i-1}$ to $b_{i-1}$ separates $\tau$ from $Q$, preserving its bound. For $i=2$ use \Cref{lem:extend}\,\ref{ext:end} also at $b_i$, since the last group has a single attachment. Its span cannot start before $z_0$. Otherwise $u_0z_0$ and $z't_0$ would be in the same group with one attachment, and the disjoint initial paths from $a_1,b_1$ to these edges would both pass through it. The same argument ensures that the first and last groups are distinct. Thus the requirements are compatible even at $i=2$. Restoration of the excursions proves the induction.

Finally, if a nontrivial bridge had inner vertices incident with both faces, an arc joining $\tau$ to $\omega$ could run through the component of inner vertices and otherwise off the graph. Both original paths $p_1q_1,p_sq_s$ must meet this component. Each enters and leaves it via two distinct attachments, giving four attachments in all, a contradiction.
\end{proof}

\begin{corollary}\label{cor:replace}
In a parallel pairing, replace a consecutive block of at least two pairs according to \eqref{eq:pairings}. Allow one singleton at each end of the original parallel pairing. If both linkages exist and agree outside the block, the new pairing admits a Tutte linkage.
\end{corollary}
\begin{proof}
Delete the singletons for now. Remove the common paths from the two ends one at a time, using the simple outer path $Q$ at each removal. Both remaining linkages survive since the common path separates them from the chosen boundary arc. Apply \Cref{lem:two} to the block. Restore the paths in reverse order by \Cref{lem:extend}. At the first extension the bridges incident with the opposite face are unchanged by the last assertion of \Cref{lem:two}. Thereafter the new outer path separates the two end faces, and the bound of two attachments at both ends persists. Restoring a singleton adds at most one attachment to bridges incident with its face, and no component gains two. This gives the Tutte bound.
\end{proof}

\subsection{Distances across the cylinder}

Let $[s,e]\subseteq[u+1,v+N]$ consist of $k$ consecutive integers in \eqref{eq:parallel}. The following sufficient condition involves only the strip, so we can vary the second cut without changing the distances.

\begin{proposition}\label{prop:join}
If
\begin{equation}\label{eq:criterion}
 \dist(L[i],R[j])\ge j-i+2\qquad (s\le i\le j<e),
\end{equation}
then $G$ has a Hamilton cycle.
\end{proposition}
\begin{proof}
On the two increasing chains of the disc denote by $p[i],q[i]$ the boundary arcs at height $i$. Change the values there to
\begin{equation}\label{eq:change}
 h(p[i])=i-2\mathbf 1_{i\ge s},\qquad h(q[i])=i-2\mathbf 1_{i\ge e}.
\end{equation}
The rules agree at the common ends, and a singleton has equal values on its two sides. Thus one rise on each chain has become a fall.

On either chain alone no absolute difference has increased. Between $p[i]$ and $q[j]$ the only increase occurs for $s\le i\le j<e$, giving difference $j-i+2$. These arcs lie in $L[i]$ and $R[j]$, respectively. Cutting cannot shorten a radial walk, so \eqref{eq:criterion} gives the Lipschitz inequality for all pairs of boundary faces. Extend the values to a face $F$ by taking the minimum of $h(D)+\dist(D,F)$ over boundary faces $D$ in the disc. The extension is integral and $1$-Lipschitz.

To keep the paths outside the block, put $f=h_A$ and restrict the extension pointwise to the interval
\[
 \bigl[f-2\mathbf 1_{f\ge s},\,f-2\mathbf 1_{f\ge e}\bigr]
\]
by taking a maximum with the lower bound and a minimum with the upper. Both bounds are $1$-Lipschitz and the boundary data are unchanged. On every corner of a path of index below $s$ the new function equals $f$, and above $e$ it equals $f-2$.

For each integer $j$ take the edges separating $h<j$ from $h\ge j$. They have even degree at interior vertices, since the changes around a vertex occur in pairs. Different levels have disjoint vertex sets, since the corner values differ by at most one. Prolong the paired terminals by short pendant edges as before, so their levels are determined by the boundary changes. The corners at a singleton have constant original height $v$ or $u+N$, where the two bounds on $h$ coincide. Thus no level uses a singleton. Each path outside the block is an entire component at its level by the corner equalities. Set these components aside. The remaining ends, by \eqref{eq:change}, are
\[
\begin{array}{c|c}
 \text{level}&\text{ends}\\ \hline
 s-1 &p_s,\ p_{s+1}\\
 i\quad(s\le i\le e-2)&p_{i+2},\ q_i\\
 e-1 &q_{e-1},\ q_e .
\end{array}
\]
At each listed level there is a path between the two odd vertices. Together with the paths set aside, these give exactly the second linkage required by \Cref{cor:replace}.

Take the resulting Tutte linkage. Outside the block the unchanged pairing joins each $q_i$ back to $p_i$ after gluing, since the block removed one path from each cycle. Contract these connections. The edges between indices differing by two form the two parity classes into paths, and the first and last pairs join them at both ends, as in \Cref{fig:join}. This also works for two indices, with two connections between them. Thus there is one cycle, spanning by \Cref{lem:cover}.
\end{proof}

If $d\ge2$, \eqref{eq:distance} gives \eqref{eq:criterion} immediately. In a counterexample we must therefore have $d=1$. In particular
\begin{equation}\label{eq:unit}
 k=\gcd(N,\sigma),\qquad \ell=\gcd(N,\sigma+1),\qquad
 \gcd(k,\ell)=1,\qquad k\ell\mid N .
\end{equation}
Both $k$ and $\ell$ are now strictly smaller than $N$.

\subsection{Equality in the distance bound}

Put $m=k-1$ and $n=\ell-1$. In a counterexample the distance test fails for either end of the edge and for every choice of $S$. We will use the resulting equalities in the opposite direction, to restrict the possible positions of alternating paths.

\begin{lemma}\label{lem:dense}
Suppose $G$ has no Hamilton cycle. For every shortest $S$ of class $\Gamma$ and every interval of $n$ successive integers there is a nonempty subinterval $[v+1,u]$ with
\[
 \dist(L[u],R[v])=u-v.
\]
Similarly every interval of $m$ successive integers contains a nonempty $[u,v]$ with $\dist(L[u],R[v])=v-u+1$.
\end{lemma}
\begin{proof}
Work modulo $N$, since translation by $\Gamma$ adds $N$ to both indices. Call the intervals in the first and second assertions members of $\cI_A$ and $\cI_B$, respectively, taking their lengths less than $N$. A shortest walk for $[v+1,u]\in\cI_A$ descends by one in $h_A$ at each step. Between its last departure from the left side before it first reaches the right side and that first arrival it gives a descending arc. Indeed, each vertex used has two successive heights and the walk uses a different step of the height at each visit. Its length is less than $N$, so neither a face nor a vertex repeats even on projection. A boundary contact at a vertex gives the required lower or higher corner. The initial and final heights of the arc lie between $v$ and $u$. Consequently all indices in $[u+1,v+N]$ are available as whole paths in the resulting disc.

For an interval $X_i=[i,i+m-1]$ let $B_i$ be the assertion that $X_i$ contains a member of $\cI_B$. For $Y_j=[j,j+n-1]$ let $A_j$ assert that $Y_j$ contains a member of $\cI_A$. We claim that
\begin{equation}\label{eq:propagation}
 B_i\ \Longleftrightarrow\ A_j
 \qquad\text{if}\qquad m+1\le (j-i)\bmod N\le N-n .
\end{equation}
Indeed, $Y_j$ then avoids $X_i$ and its successor. If $A_j$ holds, the preceding cut leaves all $k$ indices of $X_i$ and its successor available. By \Cref{prop:join} the bound \eqref{eq:criterion} fails there. Integrality and \eqref{eq:distance} give $B_i$.

For the converse $X_i$ avoids $Y_j$ and its predecessor. Exchange $A$ and $B$ and reverse the indexing. The new vertices are $L'_h=L_{-h}$, $R'_h=R_{-h-1}$, so the faces are $L'[h]=L[-h-1]$ and $R'[h]=R[-h-2]$. This exchanges the two kinds of intervals by reflection $h\mapsto-h-1$ and turns the predecessor into the successor. The same argument proves the converse.

The arc supplied by \Cref{lem:descend} leaves a block of $k$ paths. Failure of \eqref{eq:criterion} on that block gives at least one $B_i$. Since $N\ge k\ell\ge k+\ell=m+n+2$, the range in \eqref{eq:propagation} contains two consecutive offsets. Thus $B_i$ and $B_{i+1}$ are both equivalent to $A_{i+m+2}$. All $B_i$, and hence all $A_j$, hold.
\end{proof}

\section{Alternating paths on the torus}\label{sec:alternating}

Continue to suppose that $G$ has no Hamilton cycle. Recall that $d=1$ and $m=k-1$. In the universal cover every vertex lies on one of the paths $Z_i$ of the lifted $2$-factor $\cC$. Thus an edge has its ends on the same or on neighbouring paths. Orient the $Z_i$ to the right and let $F$ be their set of directed edges. Write $z^-,z^+$ for the edges entering and leaving $z$.

We use a digraph $\cD$ on $F$. From $z^-$ there is an arc to $w^+$ if $w=z$ or $zw$ is an edge of the lifted graph. Thus we can move right on any $Z_i$. A directed path in $\cD$ describes an alternating exchange. If its successive vertices are $u_jv_j$, an edge $u_jv_j$ of the factor can be replaced at its head by $u_{j+1}v_j$. At the ends of an open path this changes two degrees. We will make a second exchange to restore them.

Write $g\reach g'$ for reachability in $\cD$, allowing walks of length zero, and put
\[
 J(g,g')=\{e\in F:g\reach e\reach g'\}.
\]
The next proposition reduces the problem to finding two directed paths whose associated sets $J$ project without repeated edges.

\begin{proposition}\label{prop:exchange}
Let $x\in Z_0$, $y\in Z_m$ satisfy
\begin{equation}\label{eq:xy}
 x^-\reach y^-,\qquad x^+\reach y^+,\qquad x^+\nreach y^- .
\end{equation}
Put $J_-=J(x^-,y^-)$ and $J_+=J(x^+,y^+)$. If projection to the torus is injective on the edges of $J_-\cup J_+$, then $G$ is Hamiltonian.
\end{proposition}

\begin{proof}
The two sets are disjoint by the nonreachability in \eqref{eq:xy}, and finite by the projection hypothesis. Fix either $J=J(g,g')$. It meets consecutive lines $Z_i$, including $Z_0,\ldots,Z_m$, since a step changes the index by at most one. On each line it meets, its edges form a subpath $Z_i^J$ from $p_i$ to $q_i$, since moving right is always possible.

For any interior vertex $z$ of such a subpath and any neighbour $w$,
\begin{equation}\label{eq:neighbours}
 g\reach z^-\to w^+,\qquad w^-\to z^+\reach g'.
\end{equation}
If $J$ meets the line of $w$, then $w$ belongs to the corresponding subpath, possibly as an end. Otherwise $w$ is on one of the two lines just outside the range of $J$. There is at most one such neighbour on each outside line, over all interior vertices. For two such neighbours on the same line, the edges between them would belong to $J$ by \eqref{eq:neighbours}.

Form a disc containing these subpaths. In the band between successive lines retain the two subpaths and all edges of the band with ends on them, including chords on the same line. Place this finite drawing in a rectangle with the two subpaths on opposite sides. Glue successive rectangles along their common subpaths. On either outer side retain the chords and the possible extra neighbour in the same way. Thus every interior vertex of a subpath has all its neighbours present. The terminals on the two sides are the $p_i$ and the $q_i$ in increasing order from top to bottom. Make any extra neighbour a singleton on the corresponding end of the disc.

Use superscripts $+$ and $-$ to distinguish the two discs. On $Z_0$ an edge earlier than $x^+$ reaches $x^-$, and on $Z_m$ one earlier than $y^+$ reaches $y^-$. Hence \eqref{eq:xy} implies
\[
 x=p_0^+=q_0^-,\qquad y=p_m^+=q_m^-.
\]
Indeed $x^+$ cannot reach any of those earlier edges, and neither $x^+$ nor $y^+$ reaches $y^-$.

In each disc take a simple directed path in $\cD$ between the prescribed edges, with vertices $g_j=u_jv_j$ for $0\le j\le r$. Insert $u_{j+1}v_j$, directed towards $v_j$, for $0\le j<r$, temporarily allowing a loop for coincident ends. In $J_+$ remove $g_0,\ldots,g_{r-1}$. This preserves indegrees and replaces the list of tails $u_0,\ldots,u_{r-1}$ by $u_1,\ldots,u_r$. In $J_-$ remove $g_1,\ldots,g_r$. This preserves outdegrees and replaces the heads $v_1,\ldots,v_r$ by $v_0,\ldots,v_{r-1}$. The tails in each original list are distinct, as are the heads. The only degree changes are therefore
\[
\begin{array}{c|cc}
 &x&y\\ \hline
 J_+ \text{ (outdegree)}&1\to0&1\to2\\
 J_- \text{ (indegree)}&1\to2&1\to0 .
\end{array}
\]

Remove directed cycle components, including loops and opposite pairs on an edge. Split a terminal of degree two into consecutive terminals respecting the order of its two edges, and take each unused terminal as a singleton. We obtain disjoint paths from left to right. They pair the two lists in order. The lists differ from the original ones by omitting $p_0^+$ and repeating $p_m^+$ in the first disc, and by repeating $q_0^-$ and omitting $q_m^-$ in the second. In each disc the two possible extra neighbours contribute singletons at the ends of a parallel pairing, and there is one further singleton. Thus $\lambda\le3$. Take Tutte linkages for these same pairings by \Cref{thm:disc}.

These linkages use every interior vertex. Indeed an interior vertex of a subpath has both incident factor edges in $J$. By injectivity it cannot project to another such vertex or to the image of any subpath end. The inner vertices of a nontrivial bridge would therefore project to a nonempty set with at most three external neighbours, by \eqref{eq:neighbours}. Yet on each of $Z_0,\ldots,Z_m$ the ends of the subpath have distinct images, since the other disc uses an edge of the same cycle. These $k$ cycles are distinct, giving at least $2k\ge4$ vertices outside the set. This contradicts $4$-connectivity.

Project the two replacements to $G$. The original subpaths meet only at ends after projection. Ends shared by them retain one incoming and one outgoing edge, except that $x$ and $y$ each use two edges in one disc and none in the other. Thus every degree is two. On each of the lines $1\le i\le m$ both new pairings join $p_i$ to $q_{i-1}$. The remaining pairs are $p_m^+q_m^+$, $p_0^-q_0^-$ and the original pairs outside $[0,m]$.

On the $i$th cycle, $0\le i\le m$, contract the two portions between the indicated subpaths of $J_-$ and $J_+$, using the unchanged connections outside $[0,m]$. Denote their images by
\[
 a_i=p_i^-=q_i^+,\qquad b_i=p_i^+=q_i^- .
\]
A portion may already be just a vertex, as for $b_0=x$ and $b_m=y$. We obtain the edges $b_i a_{i-1}$ and $a_i b_{i-1}$ for $1\le i\le m$, together with $a_0b_0$ and $a_mb_m$. The first two families form two paths through successive indices, alternating between $a$ and $b$. The other two edges join their ends (\Cref{fig:chains}). This proves connectedness and hence the proposition.
\end{proof}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small,x=1.7cm,y=1.4cm]
 \draw[thick] (0,0)--(0,1) (5,0)--(5,1);
 \foreach \i in {0,...,4}{
   \draw[thick] (\i,0)--({\i+1},1);
   \draw[thick,preaction={draw=white,line width=4pt}] (\i,1)--({\i+1},0);
 }
 \foreach \i in {0,...,5}{
   \fill (\i,1) circle(1.6pt) node[above] {$a_{\i}$};
   \fill (\i,0) circle(1.6pt) node[below] {$b_{\i}$};
 }
\end{tikzpicture}
\caption{The two exchanges for $k=6$ after contraction. Each diagonal joins consecutive indices. The edges at the two ends complete a single cycle.}
\label{fig:chains}
\end{figure}

\subsection{Directed cycles and shortest curves}

The digraph $\cD$ is invariant under translations. A closed walk in the quotient on the torus has class equal to the displacement of a lift. The two ends of $AB$ determine both a restriction on these classes and a cycle attaining equality.

\begin{lemma}\label{lem:classes}
Every directed closed walk in the torus quotient has class $c$ satisfying
\begin{equation}\label{eq:sign}
 [c,\Gamma]\ge0,\qquad [c,\Gamma]=0\ \Longrightarrow\ c\in\Z_{\ge0}\Gamma.
\end{equation}
There is a directed cycle of class $\Gamma$.
\end{lemma}
\begin{proof}
For a directed cycle with successive vertices $u_jv_j$ remove from $\cC$ the edges $u_jv_j$ and insert $u_{j+1}v_j$ cyclically. Each indegree and outdegree stays one. Drop loops and pairs of opposite edges. The resulting disjoint cycles have total class $A-c$, since $c$ is read along the edges $u_jv_j$ and the connections from $v_j$ to $u_{j+1}$. Thus $A-c\in\cP$. The supporting line gives $[c,\Gamma]\ge0$, and equality places $A-c$ on $AB$, giving the second assertion of \eqref{eq:sign}. Add over directed cycles to obtain the statement for walks.

Conversely take a $2$-factor of class $B$ from \Cref{thm:spanning}. For every edge $wv$ directed towards $v$ in this factor choose the arc $v^-\to w^+$ in the quotient. Each vertex of the quotient has one incoming and one outgoing chosen arc. The classes of the resulting directed cycles sum to $A-B=\Gamma$. By \eqref{eq:sign} each is a nonnegative integral multiple of $\Gamma$, so one has class $\Gamma$.
\end{proof}

For a moment quotient only by multiples of $\Gamma$, writing reachability in this quotient as reachability modulo $\Gamma$. Let $C_0\subset F$ be the full inverse image of the strong component containing a lift of the cycle just found, and put $C_j=C_0+jT$.

\begin{lemma}\label{lem:order}
An element of $C_j$ cannot reach $C_i$ modulo $\Gamma$ if $i<j$. On each $Z_h$ the sets $C_j$ occur in increasing order, each in a nonempty finite interval of edges. Let $c_h$ be the last edge of $C_0$ on $Z_h$ and $d_h$ the first edge of $C_1$ there. In the universal cover
\begin{equation}\label{eq:forward}
 c_h\reach c_{h+1},\qquad d_h\reach d_{h+1}.
\end{equation}
\end{lemma}
\begin{proof}
A walk from $C_j$ to $C_i$ could be continued inside $C_i$ modulo $\Gamma$ to the translate of its start by $(i-j)T$. This gives a closed walk on the torus of class $(i-j)T+r\Gamma$, impossible for $i<j$ by \Cref{lem:classes}. Repeating the lifted cycle of class $\Gamma$ meets every line, since the index changes by $N$ in a period and at most one per step. Moving right along a line proves both the interval property and the ordering. Neighbouring intervals on either side imply finiteness.

Through each edge of $C_0$ modulo $\Gamma$ there is a closed walk of positive winding number. Go to the cycle, traverse it and return. The two connecting portions together have nonnegative winding by \eqref{eq:sign}. A lift starting at $c_h$ must visit $C_0$ on $Z_{h+1}$, whence it can move right to $c_{h+1}$. A corresponding lift in $C_1$ ending at $d_{h+1}$ visits $Z_h$ at an edge reachable from $d_h$ by moving right. This proves \eqref{eq:forward}.
\end{proof}

Call $X\subset F$ \emph{closed} if every arc starting in $X$ ends in $X$. A closed set meeting every line in a nonempty proper subset consists on $Z_i$ of all edges to the right of some vertex $z_i$. Such sets have a useful geometric description.

\begin{lemma}\label{lem:closed}
Given vertices $z_i\in Z_i$, the set of edges to their right on their respective lines is closed if and only if $z_i$ and $z_{i+1}$ are incident with a common face in the band between their lines for every $i$.
\end{lemma}
\begin{proof}
An arc leaving the set is equivalent to an edge joining a vertex strictly to the right of its $z_i$ to one strictly to the left of its $z_j$. In each band all vertices are on the boundary and the remaining edges are noncrossing chords, possibly with both ends on one line. Exactly the chords of the kind just described separate the two specified vertices in that band. If there are none, an arc joining the vertices in the band with as few crossings as possible has no crossings. Indeed, one can avoid chords incident with an end and avoid crossing a chord twice by following it closely, so any chord crossed would separate the ends. Local finiteness ensures that only finitely many chords enter this argument.
\end{proof}

Let $\cX$ consist of the closed, $\Gamma$-invariant sets $X$ containing $C_{j+1}$ and disjoint from $C_j$ for some $j$. Denote the corresponding vertices by $z_i(X)$. By \Cref{lem:closed} join successive vertices inside the indicated faces, periodically under $\Gamma$. On each line the vertices for $X$ and $X+T$ are strictly ordered, with an edge of $C_{j+1}$ between them since $C_{j+1}\subseteq X$ and $C_{j+1}\cap(X+T)=\emptyset$. The joining arcs can be taken disjoint from their translates, since the resulting closed curve has class $\Gamma$ and visits just $N$ vertices per period, so \Cref{lem:cut} applies. We have obtained a shortest curve $S_X$ with
\[
 L_i=z_i(X),\qquad R_i=z_i(X+T).
\]
One example is $X_0$, the set of edges not reaching $C_0$ modulo $\Gamma$. It contains $C_1$ by \Cref{lem:order}. On $Z_i$ the vertex $z_i(X_0)$ is the head of $c_i$, since a later edge reaching $C_0$ would itself be in $C_0$.

\begin{lemma}\label{lem:bound}
Let $X\in\cX$ and let $g\reach g'$ with $g\in X$ on $Z_i$ and $g'$ on $Z_j$. For any positive integer $r$,
\[
 i-j-1\ge r(\ell-1)\quad\Longrightarrow\quad g'\in X+rT .
\]
\end{lemma}
\begin{proof}
First choose $\ell-1$ consecutive indices strictly between $j$ and $i$. By \Cref{lem:dense} for $S_X$ these contain $[v+1,u]$ with a radial walk of length $u-v$ from $L[u]$ to $R[v]$. It descends at every step and so visits a vertex $w_h$ on each $Z_h$ for $h=u,u-1,\ldots,v+1$. Replace the sequence of vertices defining $X$ by
\[
 z_h(X)\quad(h>u),\qquad w_h\quad(v<h\le u),\qquad
 z_h(X+T)\quad(h\le v).
\]
Successive vertices share a face, including at the joins by $L[u]$ and $R[v]$. The new set is closed by \Cref{lem:closed}, contains $g$ and hence contains $g'$. On $Z_j$ it agrees with $X+T$.

For $r$ intervals of $\ell-1$ consecutive indices, take them disjointly in decreasing order between $i$ and $j$. Use the same construction successively for $X,X+T,\ldots,X+(r-1)T$, keeping the already chosen vertices on the higher indices. If two chosen subintervals abut, the common face at the join is the face of the intermediate translated cut in that band. The resulting set is closed and agrees with $X+rT$ on $Z_j$.
\end{proof}

\subsection{Choosing the two paths}

We may orient the edge so that
\begin{equation}\label{eq:beta}
 \beta=N-\sigma\ge k+\ell-1 .
\end{equation}
Indeed, on exchanging its ends take $T-\Gamma$ as the new transverse translation. The new shift is $N-\sigma-1$, so the two possible values of $\beta$ sum to $N+1$. By \eqref{eq:unit}, $N\ge k\ell\ge 2(k+\ell-2)$, which gives \eqref{eq:beta} by integrality. Also $\sigma\ge k$, as $k\mid\sigma$ and $\sigma=0$ would give $\ell=1$. Use this orientation for $\cC$ and $\cD$.

\begin{lemma}\label{lem:choice}
We can number the lines so that $c_0+T\nreach d_m$. With this numbering there are vertices $x\in Z_0$, $y\in Z_m$ satisfying \eqref{eq:xy}, with $y^+=d_m$ and $x^+$ strictly after $c_0$ and no later than $d_0$. Moreover,
\begin{align}
 x^+&\nreach y^-+h\Gamma &&(h\in\Z),\label{eq:periodic}\\
 x^+&\nreach y^-+T+h\Gamma &&(h\le-1).\label{eq:next}
\end{align}
\end{lemma}
\begin{proof}
Suppose $c_i+T\reach d_{i+m}$ for every $i$. Put $\alpha=\sigma-m>0$. The edge $c_{j-m}+T$ is the last of $C_1$ on $Z_{j+\alpha}$, so
\[
 d_{j+\alpha}\reach c_{j-m}+T\reach d_j .
\]
Take $q\alpha\ge N$. By \eqref{eq:forward} we can go from $d_j+\Gamma=d_{j+N}$ to $d_{j+q\alpha}$, then back to $d_j$ by the displayed relation. This contradicts \eqref{eq:sign} for $-\Gamma$. Renumber so that $c_0+T\nreach d_m$.

Take $y$ with $y^+=d_m$. The edge $c_0$ reaches $c_m$ and hence $y^-$. But $d_0$ cannot reach $y^-$, since $y^-$ reaches $C_1$ and lies strictly before it. Let $x^+$ be the first edge of $Z_0$ not reaching $y^-$. This gives the asserted position of $x^+$, and $x^-\reach y^-$ while $x^+\reach d_0\reach d_m=y^+$.

For $h>0$ a walk from $x^+$ to $y^-+h\Gamma$ must meet $Z_m$. Its first edge there is at or after $y^+$, since it cannot reach $y^-$. This would put $y^-$ in the same strong component as $y^+$ modulo $\Gamma$, a contradiction. For $h<0$ the target is at least $N-m\ge\ell$ indices above $Z_0$. It lies outside $X_0+T$ since $y^-$ precedes $C_1$, whereas $x^+\in X_0$. This contradicts \Cref{lem:bound} with $r=1$, proving \eqref{eq:periodic}.

Let $X$ consist of the edges reached from $x^+$ modulo $\Gamma$. Then $C_1\subseteq X$ since $x^+\reach y^+$. All of $C_0$ reaches $y^-$ modulo $\Gamma$, so $X$ misses $C_0$ by \eqref{eq:periodic}. Hence $X\in\cX$. Its defining vertices on $Z_0$ and $Z_m$ are $x$ and $y$, as it contains their outgoing edges and neither incoming edge. Now $y^-+T+h\Gamma$ lies outside $X+T$, and for $h\le-1$ its index is at most $m-\beta\le-\ell$. Apply \Cref{lem:bound} to $X$ to obtain \eqref{eq:next}.
\end{proof}

\mainThm*
\begin{proof}
Delete loops and redundant parallel edges. The planar case is Tutte's theorem~\cite{Tut56}. For a nonplanar counterexample choose $AB$ maximizing $N$ as in \Cref{sec:joining}. By \Cref{thm:spanning} we have $k,\ell\ge2$ and may take $k<N$. Then \Cref{prop:join} forces $d=1$, so we have \eqref{eq:unit}. Orient the edge as in \eqref{eq:beta} and take $x,y$ from \Cref{lem:choice}. By \Cref{prop:exchange} it remains to prove injectivity on $J_+\cup J_-$.

Suppose $J$ meets $J'+w$, where $J,J'$ are each $J_+$ or $J_-$, and $w=\nu T+h\Gamma$ is nonzero. Interchange the sets if necessary so that $\nu\ge0$. The initial edge defining $J$ reaches the final edge defining $J'+w$, and conversely the initial edge for $J'+w$ reaches the final edge for $J$. Each of $x^\pm$ is at or after $c_0$, and each of $y^\pm$ at or before $d_m$. Hence $c_0+w\reach d_m$, ruling out $\nu\ge2$ by \Cref{lem:order}.

If $\nu=1$, then $x^++w$ lies strictly after $C_1$ on its line, so it cannot reach $C_1$ even modulo $\Gamma$. Also $x^-+w$ cannot reach $y^-$, since this would make $y^-$ mutually reachable with $C_1$ modulo $\Gamma$. Thus the only possible intersection gives
\[
 x^-+T+h\Gamma\reach y^+,\qquad x^+\reach y^-+T+h\Gamma .
\]
For $h\ge0$, \eqref{eq:forward} gives $c_0+T\reach c_0+T+h\Gamma\reach x^-+T+h\Gamma$, contradicting $c_0+T\nreach d_m$. For $h<0$ the second relation contradicts \eqref{eq:next}.

Finally if $\nu=0$ take $h>0$ by symmetry. Since $x^-\reach x^+$ and $y^-\reach y^+$, the intersection implies $x^-\reach y^+-h\Gamma$. Here $x^-\in X_0-T$, whereas $y^+-h\Gamma\notin X_0+T$. The target line has index $j=m-hN$, so
\[
 -j-1\ge N-k\ge k(\ell-1)\ge2(\ell-1).
\]
This contradicts \Cref{lem:bound} for $X_0-T$ and $r=2$. There is no such translate. The two exchanges therefore give a Hamilton cycle, completing the proof.
\end{proof}

\subsection*{AI Declaration}
The proof was discovered by OpenAI's GPT-6.3 Astra under the substantial direction of the author. The manuscript and the Lean formalization were written by Anthropic's Claude Opus~5.5. The author takes full responsibility for the content.

\end{document}